\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{microtype,enumitem}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Ben Lund},pdftitle={An asymptotically sharp bound on the column number of Delta-modular matrices}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}

\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\setlist[enumerate]{leftmargin=2.1em,label=\textup{(\roman*)},itemsep=3pt,topsep=4pt}
\title{An asymptotically sharp bound on the\\ column number of $\Delta$-modular matrices}
\author{Ben Lund\thanks{\raggedright Institute of Mathematics and Interdisciplinary Sciences,
Xidian University, Xi'an, China.\newline Email: \href{mailto:lund.ben@gmail.com}{\texttt{lund.ben@gmail.com}}.}}
\date{December 26, 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $A$ be an integer matrix of rank $r$ with $r$ rows and nonzero columns distinct up to sign. If every maximal minor has absolute value at most $\Delta$, then $A$ has at most $\binom{r+1}{2}+O((\Delta-1)r)$ columns, with an absolute implied constant. For $\Delta=1$, this recovers Heller's theorem. The order of the additive term $O((\Delta-1)r)$ is sharp uniformly in both parameters.
\end{abstract}



\section{Introduction}

We call a full row rank matrix $A\in\Z^{r\times n}$ \emph{$\Delta$-modular} if every $r\times r$ minor has absolute value at most $\Delta$.
We take $\Delta$ to be a positive integer.
Throughout, columns \emph{distinct up to sign} satisfy $v_i\ne\pm v_j$ for $i\ne j$.
In particular, distinct positive multiples of one vector are allowed.

\begin{theorem}\label{thm:main}
Let $A\in\Z^{r\times n}$ be $\Delta$-modular, with nonzero columns distinct up to sign. Then
\begin{equation}\label{eq:main}
 n\le \binom{r+1}{2}+C(\Delta-1)r .
\end{equation}
One may take $C=10^9$.
\end{theorem}

We have made no serious attempt to optimize the constant $C$.
Allowing both signs and the zero column changes the bound on the number of distinct columns to twice the right side of~\eqref{eq:main}~plus~one.

For $\Delta=1$ we recover Heller's theorem \cite{Heller}. Lee, Paat, Stallknecht and Xu \cite[Proposition~1 and the discussion following it]{LPSX} constructed examples with $\binom{r+1}{2}+(\Delta-1)r$ columns and conjectured that this number is optimal. Averkov and Schymura \cite[Theorem~2]{AS} disproved the exact conjecture for $\Delta\in\{4,8,16\}$. Theorem~\ref{thm:main} determines the order of the excess over Heller's bound for~all~$r$~and~$\Delta$.

Two weaker forms of the exact conjecture appear in the literature. Averkov and Schymura \cite[discussion after Conjecture~1]{AS} singled out the consequence that the maximum is $O(r^2+\Delta r)$ and asked explicitly for an $O(\Delta r^2)$ bound \cite[Question~3]{AS}. Pribytkova, Gribanov, Taletskii and Moiseev \cite[Section~1]{PGTM} state the prediction $\Theta(r^2+\Delta r)$ for sufficiently large $r$ or $\Delta$, attributing it to Lee et al.\ and Averkov and Schymura. The stronger additive form appears in Paat, Stallknecht, Walsh and Xu \cite[Section~5]{PSWX}, who suggest $\binom{r+1}{2}+O((\Delta-1)(r-1))$ for pairwise nonparallel columns. Theorem~\ref{thm:main} implies this for $r\ge2$, even when distinct positive multiples are allowed.

Paat et al.\ \cite[Theorem~1.3]{PSWX} obtained $\binom{r+1}{2}+80\Delta^7r$ for pairwise nonparallel columns when $r$ is sufficiently large in terms of $\Delta$. For the exact results at $\Delta=2,3$ see \cite{LPSX,OW,PWX}, with a sufficiently large rank required for $\Delta=3$. Kroeker and Lund \cite[Theorem~1.6 and Lemma~5.3]{KL} showed that allowing nonzero columns distinct up to sign adds at most $3(\Delta-1)$ to a bound for nonparallel columns, and proved the uniform bound $(2\Delta-1)\binom{r+1}{2}$. Pribytkova et al.\ \cite{PGTM} obtained $O(\Delta r^2)$ via the shifted Heller constant.

\subsection*{How the proof works}
We proceed by induction on the rank $r$, proving the bound simultaneously for all $\Delta$. In each step of the induction, we contract a single column or a set of linearly independent columns. Contracting a column means quotienting by its span and discarding zeros and repetitions up to sign. We can afford to lose $r$ columns when contracting a single column, since $\binom{r+1}{2}-\binom r2=r$. We show that either a single contraction loses at most $r$ columns, or a sequence of at most $2\Delta$ contractions reduces the determinant bound by at least half while losing only $O(\Delta r)$ columns in total.

The key to bounding the number of lost columns is to contract a smallest linearly independent set that becomes dependent modulo some prime. We do this one element at a time. When $k\ge3$ contractions remain, every nonzero projected column has at most two preimages, and the set of projected columns with two preimages has no dependent subset of size less than $k$. We use this to bound the loss in the next contraction by
\[
 O\left(r+\Delta+\frac{\Delta r}{k^2}\right).
\]
When at most two contractions remain, a projected column may have many preimages, and we use a weighted estimate to control the loss.

The threshold $k=3$ has a simple explanation. When $k\ge3$, every pair of linearly independent columns remains independent modulo every prime. If three columns have the same nonzero projection, then, in suitable lattice coordinates and after adjusting signs, they have the form $(a_1,v),(a_2,v),(a_3,v)$ with $v\ne0$ and distinct integers $a_1,a_2,a_3$. Two of the $a_i$ have the same parity, so the corresponding columns are linearly independent but become dependent modulo $2$, a contradiction. When at most two contractions remain, this argument no longer applies.

Section~\ref{sec:reduction} gives the rank induction assuming these estimates. Sections~\ref{sec:regular}--\ref{sec:counts} develop their common ingredients. Sections~\ref{sec:weighted} and~\ref{sec:girth} prove the weighted estimate and the estimate for long circuits, respectively.

\subsection*{Relationship to earlier work}
Heller \cite{Heller} showed that for $\Delta=1$ the projected columns with multiple preimages are linearly independent. Lee et al.\ \cite[Section~3]{LPSX} study circuits among these columns for $\Delta=2$. Their choice of a smallest independent set whose sum is even in every coordinate is the case $p=2$ of choosing a smallest independent set that becomes dependent modulo $p$.

Our determinant variation inequality extends the calculation used by Paat et al.\ \cite[Proposition~2.1]{PSWX} to bound the rank of spikes. Their exclusion of large stacks \cite[Proposition~2.2]{PSWX} also uses the multiplication of determinant factors under successive contractions. Here we use the number of contractions still to be made to control the lengths of circuits at each stage. This lets us bound the total loss even when individual contractions are expensive.

Following Averkov and Schymura \cite{AS}, we group columns by their residues in the coordinates of a maximum determinant basis. We use results of Pribytkova et al.\ \cite{PGTM} and Kroeker and Lund \cite{KL} to count within one class. To count across classes we bound how many residues can occur for a given projection onto integral rows, in aggregate over the projected directions. To control multiplicities, we use a weighted consequence of McGuinness's circuit cover conjecture \cite{McG}, established in the companion paper \cite[Corollary~2]{LundCover}. We invoke this result only in the proof of Lemma~\ref{lem:regular}(i). For the long-circuit estimate, we combine the decomposition of regular matroids \cite{GTV,Seymour,Truemper} with Haussler's packing argument \cite{Haussler,Mustafa}.

\section{Contraction and the rank induction}\label{sec:reduction}
Throughout this section the columns are nonzero and distinct up to sign unless otherwise specified.
We view them as vectors in a lattice with a chosen basis.
All spans and ranks are over $\R$ unless a different field is indicated.
A \emph{circuit} is a minimally dependent set of columns.
A configuration is \emph{simple} if its columns are nonzero and pairwise nonparallel.
A \emph{basis of columns} is a maximal independent subset.
It need not be a basis of the lattice.

\subsection{Indices and quotients}
The saturated lattice of a subspace $W$ spanned by integer vectors is $\Lambda_W=W\cap\Z^r$. For an independent set $S$ spanning $W$ define its \emph{index} by
\[
 \iota(S)=[\Lambda_W:\textstyle\sum_{x\in S}\Z x].
\]
Here $[\Lambda:\Lambda']$ is the number of cosets of the sublattice $\Lambda'$ in $\Lambda$.
We call $S$ \emph{primitive} if $\iota(S)=1$.
For a single vector its index is the gcd of its entries, also called its \emph{content}.
We put $\iota(\varnothing)=1$.

Let $W$ be a $k$-dimensional subspace spanned by integer vectors.
To compute the determinant of $k$ integer vectors in $W$, we express them in any lattice basis of $\Lambda_W$ and take the determinant of the resulting $k\times k$ matrix.
Its absolute value is independent of the choice of lattice basis, since any two such bases are related by a unimodular transformation.

To \emph{contract} $S$, project to $\Z^r/\Lambda_W$, discard zero vectors and keep one representative of each pair $\{v,-v\}$ that occurs, removing repetitions.
We retain distinct positive multiples.
Changing the sign of any column is harmless.
We call the decrease in the number of columns the \emph{loss}.
In particular, we never divide a surviving column by its content.
This convention avoids a separate estimate for the number of parallel columns.

For example, take $(1,0,0),(1,2,0),(0,0,1)$ in $\Z^3$.
The first two columns are individually primitive but have index two together.
After contracting the first, the second has image $(2,0)$.
Its content records the index of the pair.
Contracting this image means quotienting by $\Z(1,0)$, so the quotient is a free lattice and the last column has image $1$.

\begin{lemma}\label{lem:index}
Let $X$ be the columns of a $\Delta$-modular matrix. Let $S\subseteq X$ be independent.
\begin{enumerate}
\item Any subset of $X$, considered in the saturated lattice of its span, has maximal minors bounded in absolute value by $\Delta$.
In particular $\iota(S)\le\Delta$.
\item Contracting $S$ leaves determinant bound $\lfloor\Delta/\iota(S)\rfloor$.
\item If $P\subseteq S$ and $\overline{S\setminus P}$ denotes the images of the other members after contracting $P$, then
\[
 \iota(S)=\iota(P)\,\iota(\overline{S\setminus P}).
\]
Successive contractions of the members of $S$ give the same configuration up to signs as contracting $S$ at once.
\end{enumerate}
\end{lemma}
\begin{proof}
A basis of $\Lambda_W$ extends to a lattice basis of $\Z^r$ \cite[Chapter~I, Theorem~I, Corollary~3]{Cassels}.
Indeed, one can divide a nonzero vector of $W\cap\Z^r$ by its content and then send the primitive vector to the first unit vector by integer elementary row operations using the Euclidean algorithm.
Continue in the remaining coordinates.
Any change of basis within the resulting first block also extends.
In these coordinates the columns of $S$ are $\left(\begin{smallmatrix} B\\0\end{smallmatrix}\right)$ with $\abs{\det B}=\iota(S)$, by the determinant formula for lattice index.
Indeed, triangularize $B$ by unimodular row operations. Reducing from the last coordinate upwards gives one representative per coset with $0\le x_i<|B_{ii}|$ in the triangular coordinates.

Complete a basis of a restriction to a full basis of columns.
Its determinant factors as the determinant in the restriction times a nonzero integer from the complementary block.
This proves~(i).
Using $S$ as the first block gives (ii), since every quotient basis can be lifted to complete $S$.
The same factorization inside $\Lambda_W$, starting with the span of $P$, gives (iii).
The successive quotients just delete successive blocks of coordinates.
A column already zero or equal up to sign to another stays so in each further quotient.
\end{proof}

Thus an independent $S$ is nonprimitive precisely when it becomes dependent modulo some prime.
Indeed the change of lattice basis stays invertible after reduction, and the square block $B$ becomes singular exactly at primes dividing $\iota(S)$.

\subsection{One contraction}
Choose a column $x$.
Use a lattice basis starting with the primitive vector in its direction, so $x=(m,0)$ for some $m\ge1$.
At most $\Delta$ columns lie on this line, since their contents are distinct positive integers at most $\Delta$.
Write every other column as $(a,v)$ with $a\in\Z$ and $v\ne0$, changing signs so that the first nonzero entry of $v$ is positive.
Define
\[
 A_v=\{a:(a,v)\text{ occurs}\},\qquad
 Y=\{v:|A_v|\ge2\},\qquad s=\rank Y.
\]
Thus $Y$ is the set of nonzero projected columns with at least two preimages.
The \emph{width} of a nonempty finite set of integers is the difference between its largest and smallest elements.
For each $v\in Y$, define
\[
 h_v=\max A_v-\min A_v.
\]
Thus $h_v$ is the width of $A_v$.
Only exact repetitions of $v$ cost columns off the line of $x$. Since $|A_v|-1\le h_v$, the loss is at most
\begin{equation}\label{eq:loss}
 \Delta+\sum_{v\in Y}h_v .
\end{equation}

\newpage
\begin{lemma}[Determinant variation]\label{lem:variation}
Let $Y$ be a finite set of integer vectors of rank $s>0$, and assign a nonnegative weight $h_v$ to each $v\in Y$. Consider the inequality
\begin{equation}\label{eq:variation}
 \sum_{i=0}^{s}h_{v_i}
 \left|\det(v_0,\ldots,\widehat{v_i},\ldots,v_s)\right|\le 2\Delta
\end{equation}
for every tuple $v_0,\ldots,v_s$ from $Y$, with repetitions allowed.
Here the hat denotes omission, and determinants are computed in the saturated lattice of the span of $Y$.
\begin{enumerate}
\item The set $Y$ and weights $h_v$ obtained by contracting a column of a $\Delta$-modular matrix as above satisfy \eqref{eq:variation}.
\item If $Y$ satisfies \eqref{eq:variation}, then every subset of positive rank satisfies \eqref{eq:variation} with the same weights and the same $\Delta$, replacing $s$ by the rank of the subset and computing determinants in the saturated lattice of its span.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(i)} The space above $\spn Y$ is spanned by $x$ and lifts of a basis of $Y$.
Its saturated lattice is the direct product of $\Z$ and the saturated lattice of $\spn Y$.
Hence every choice of lifts $(a_i,v_i)$ has determinant in $[-\Delta,\Delta]$ by Lemma~\ref{lem:index}(i), including determinant zero for repeated columns.
Expand in the first row.
The difference between the largest and smallest determinant is exactly the left side of \eqref{eq:variation}, since each $a_i$ can independently take either endpoint of $A_{v_i}$.

\noindent\textup{(ii)} Let $Y'\subseteq Y$ have rank $t>0$. The case $t=s$ is immediate.
For $t<s$, extend a lattice basis of the saturated lattice of $\spn Y'$ to one of the saturated lattice of $\spn Y$.
Choose $u_1,\ldots,u_{s-t}\in Y$ whose images form a basis of $\spn Y/\spn Y'$.
Apply \eqref{eq:variation} to $v_0,\ldots,v_t,u_1,\ldots,u_{s-t}$, where $v_0,\ldots,v_t\in Y'$.
Omitting any $u_j$ gives determinant zero, since the remaining columns include $t+1$ vectors from $\spn Y'$.
Omitting any $v_i$ gives a block triangular matrix. Its determinant is the corresponding $t$-dimensional determinant times the determinant of the last $s-t$ coordinates of the $u_j$.
This common factor is a nonzero integer, so the desired inequality follows.
\end{proof}

The next lemma uses the determinant argument for spikes in \cite[Proposition~2.1]{PSWX}. It also records the lower bound on circuit length needed here.

\begin{lemma}\label{lem:short}
Suppose $k\ge3$ and every independent set of fewer than $k$ columns is primitive.
Then $Y$ is simple, all $h_v=1$, and the loss is $1+|Y|$.
Every circuit of $Y$ has size between $k$ and $2\Delta$.
\end{lemma}
\begin{proof}
All columns are primitive and hence no two are parallel.
Every $v$ is primitive by applying Lemma~\ref{lem:index}(iii) to the pair $x,(a,v)$.
The index of the pair $(a,v),(a',v)$ for $a\ne a'$ is $|a-a'|$, as one sees in the lattice basis $(1,0),(0,v)$ of their span.
Thus each repeated image has precisely two lifts at consecutive heights.

For a circuit of length $\ell$, compute the determinants of its lifts in the saturated lattice above its $(\ell-1)$-dimensional span.
Each cofactor in the first row is a nonzero integer.
The determinant therefore varies over a range of length at least $\ell$ and at most $2\Delta$.
As $\ell\ge3$, some choice has absolute determinant at least two.
These $\ell$ lifts are independent and nonprimitive, whence $\ell\ge k$.
\end{proof}

\begin{corollary}\label{cor:cheap}
If every independent set of size at most $2\Delta$ is primitive, any single contraction at rank $r$ loses at most $r$ columns.
In particular, for $\Delta=1$ there are at most $\binom{r+1}{2}$ columns.
\end{corollary}
\begin{proof}
Take $k=2\Delta+1$ in Lemma~\ref{lem:short}.
Then $Y$ is independent, so $|Y|\le r-1$.
When $\Delta=1$ the hypothesis holds in every quotient by Lemma~\ref{lem:index}.
Summing the losses gives Heller's bound \cite{Heller}.
\end{proof}

\subsection{Two estimates and the proof of the theorem}
We state the two estimates for projected columns with multiple preimages. Propositions~\ref{prop:weighted} and~\ref{prop:girth} are proved in Sections~\ref{sec:weighted} and~\ref{sec:girth}, respectively.
In both, $Y$ is a finite set of nonzero integer vectors distinct up to sign, $s=\rank Y$, and the weights $h_v\ge1$ satisfy \eqref{eq:variation} in the saturated lattice of $\spn Y$.
An empty set contributes zero.
Fix $C=10^9$.

\begin{proposition}[Weighted estimate]\label{prop:weighted}
Assume \eqref{eq:main} holds in all ranks strictly less than $r$, for all positive integer determinant bounds. If $s<r$, then
\begin{equation}\label{eq:weighted}
 \sum_{v\in Y}h_v\le \frac{C}{8}\Delta s .
\end{equation}
\end{proposition}

\begin{proposition}[Estimate for long circuits]\label{prop:girth}
Suppose all $h_v=1$ and every circuit in $Y$ has at least $k$ elements, where $k\ge3$. Then
\begin{equation}\label{eq:girth}
 |Y|\le10^7\left(s+\Delta+\frac{\Delta s}{k^2}\right).
\end{equation}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Propositions~\ref{prop:weighted} and~\ref{prop:girth}]
We induct on $r$ simultaneously for all $\Delta$.
Rank zero is immediate, and rank one has at most $\Delta$ columns.
If every independent set of size at most $2\Delta$ is primitive, contract one column.
Corollary~\ref{cor:cheap} and induction give
\[
 n\le r+\binom r2+C(\Delta-1)(r-1)\le\binom{r+1}{2}+C(\Delta-1)r .
\]
This includes $\Delta=1$.

Otherwise let $S$ be a smallest independent nonprimitive set and put $t=|S|\le\min(r,2\Delta)$.
Contract its elements in any order.
The remaining members always have independent images, so each of their representatives is available when needed.
After a proper prefix of $j$ elements has been contracted, every independent set of fewer than $k=t-j$ images is primitive.
Indeed, adjoining any lifts to the prefix gives an independent set of fewer than $t$ original columns, and Lemma~\ref{lem:index}(iii) applies.

For $k\ge3$, Lemma~\ref{lem:short} and Proposition~\ref{prop:girth} bound the loss by
\[
 1+10^7\left(r+\Delta+\frac{\Delta r}{k^2}\right).
\]
Summing over these contractions gives a loss of at most $5\cdot10^7\Delta r$, since $tr\le2\Delta r$, $t\Delta\le\Delta r$ and $\sum_{k\ge3} k^{-2}<1$.
For each of the at most two contractions with $k\le2$, apply \eqref{eq:loss} and Proposition~\ref{prop:weighted}.
Its rank hypothesis holds because $Y$ has rank at most $r-1$.
These contractions together cost at most $2\Delta+(C/4)\Delta r$.
Hence the total loss is at most $(C/2)\Delta r$.

The final quotient has rank $r-t$ and determinant bound at most $\lfloor\Delta/2\rfloor$ by Lemma~\ref{lem:index}(ii). Applying induction to it gives
\[
 n\le\frac C2\Delta r+\binom{r-t+1}{2}
   +C\left(\left\lfloor\frac{\Delta}{2}\right\rfloor-1\right)(r-t)
 \le \binom{r+1}{2}+C(\Delta-1)r .
\]
This also covers $t=1$, when the contracted column itself has content greater than one.
\end{proof}

\section{Two estimates for regular matroids}\label{sec:regular}

We use matroid terminology to describe dependence among columns.
A restriction is obtained by deleting elements.
A matroid is \emph{binary} if it is representable over $\F_2$, and \emph{regular} if representable over every field.
A matrix is \emph{totally unimodular} if every square minor belongs to $\{0,1,-1\}$.
Tutte proved that a matroid is regular if and only if it admits a totally unimodular representation \cite[Theorem~6.6.3]{Oxley}.
A graphic matroid has the edges of a graph as its elements and the forests as its independent sets.
A cographic matroid is its dual, so its bases are the complements of spanning forests.
See \cite{Oxley} for background.

Assign a nonnegative weight $w(e)$ to each element of a simple regular matroid and write $w(S)=\sum_{e\in S}w(e)$. We first bound the total weight in terms of the rank and upper bounds on the weights of individual elements and circuits. We then choose a basis suitable for random projection.

The first estimate follows from the weighted form of McGuinness's conjecture \cite[Conjecture~5.1]{McG} proved in \cite[Corollary~2]{LundCover}. For comparison, see McGuinness \cite[Theorem~1.5]{McG} for the unweighted bound and Bondy and Fan \cite{BF} for weighted graphs.

\begin{lemma}\label{lem:regular}
Let $M$ be a simple regular matroid of rank $a$ on $E$, and let $L\ge0$.
\begin{enumerate}
\item If $w:E\to[0,L]$ and $\sum_{e\in F}w(e)\le L$ for every circuit $F$, then
\[
 \sum_{e\in E}w(e)\le aL .
\]
\item Suppose all circuits have size at most $L$.
There is a basis $B$ with the following property.
In any full row rank totally unimodular representation, make $B$ the identity by a change of coordinates, then retain each row independently with probability $\theta$.
If $N$ is the number of distinct nonzero directions of the resulting columns, then
\[
 \E N\le 24a+12\theta^2La .
\]
Here two nonzero vectors determine the same direction if they are proportional.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(i)} Let $c$ be the number of singleton components. Each consists of a coloop and contributes at most $L$. Every other component is simple, connected and regular, hence binary with no Fano minor. By \cite[Corollary~2]{LundCover} its total weight is at most half its rank times the maximum weight of a circuit in the component. Since ranks add over components,
\[
 w(E)\le cL+\tfrac12(a-c)L\le aL .
\]

\noindent\textup{(ii)} We argue by induction on the number of elements.
After making $B$ the identity matrix, we identify each basis element with the corresponding row.
Deleting a set of rows then amounts to contracting the corresponding basis elements, whose columns become zero and can be discarded.
Thus $N$ counts the parallel classes of nonloops in the contraction, independently of the representation.
We may therefore work over $\F_2$, where $N$ simply counts distinct nonzero columns.

The assertion is immediate for the empty matroid.
If $M$ is disconnected, apply induction to each component and take the union of the resulting bases. The bounds add since the ranks do.
Hence assume that $M$ is connected.

\step{Decomposition}
We claim that we can write $E=X\sqcup Y$, with $X$ nonempty, so that $M|X$ is graphic, cographic or a restriction of the ten-element matroid $R_{10}$ and, writing $b=\rank(X)$ and $d=a-\rank(Y)$, we have
\[
 d\ge\max\{1,b-2\}.
\]
In particular, $b\le3d$.

If $M$ is graphic, cographic or isomorphic to $R_{10}$, take $X=E$.
Otherwise, by Truemper's refinement of Seymour's decomposition theorem \cite[Theorem~11.3.16]{Truemper}, in the form of \cite[Definition~4.13 and Theorem~4.19]{GTV}, $M$ is a $j$-sum, $j\in\{2,3\}$, of two regular matroids, the first of which is graphic, cographic or isomorphic to $R_{10}$.
Let $X$ and $Y$ consist of the elements of the first and second summands, respectively, outside their common set.
The restriction $M|X$ agrees with the corresponding restriction of the first summand \cite[Lemma~2.6]{DK}.
By \cite[(2.2) and (2.9)]{Seymour},
\[
 \rank(X)+\rank(Y)=a+j-1.
\]
Moreover, $|X|\ge2$ if $j=2$ and $|X|\ge4$ if $j=3$.
Since a simple binary matroid of rank $b$ has at most $2^b-1$ elements, $b\ge j$.
Thus $d=b-j+1\ge\max\{1,b-2\}$, as claimed.

\step{Choosing the basis}
By induction, choose a basis $B_Y$ of $M|Y$ satisfying (ii).
Choose a basis $T$ of $M|X$, taking a depth-first spanning forest of a representing graph if $M|X$ is graphic.
Extend $B_Y$ greedily to a basis $B$ of $M$ using elements of $T$. Exactly $b-d\le2$ elements of $T$ are skipped.

The columns in $Y$ have zero coordinates outside $B_Y$, so by induction their expected contribution is at most $(24+12\theta^2 L)(a-d)$.
Let $N_X$ count the distinct nonzero projected columns from $X$.
Since $b\le3d$, it suffices to show that
\[
 \E N_X\le (8+4\theta^2 L)b.
\]

\step{The sparse cases}
A simple cographic matroid of rank $b$ has at most $3b$ elements.
Indeed, the minimal nonempty edge cuts of a representing graph are the circuits of the matroid, so there is no edge cut of size one or two.
Thus each component with at least two vertices has minimum degree at least three.
If such a component has $m$ edges and $n$ vertices, then $2m\ge3n$, so $m\le3(m-n+1)$.
The latter inequality also holds for single-vertex components.
Summing over components gives the assertion by the rank formula for the dual matroid.
A simple restriction of $R_{10}$ likewise has at most $3b$ elements, by the binary bound for $b\le3$ and the bound of ten otherwise.
In either case $N_X\le3b$.

\step{The graphic case}
We use the same depth-first search observation as Birmel\'e \cite[proof of Theorem~1]{Birmele} in his proof relating treewidth and circumference.
Every edge joins an ancestor and a descendant in $T$, since the search finishes exploring a subtree before leaving it.
Over $\F_2$ its column is the sum of the columns of the forest edges on the path between its endpoints.
For a nonforest edge this follows from the circuit formed by the edge and the path, which also shows that the path has length at most $L-1$.

First omit the skipped forest edges from these sums.
For each fixed sample, a nonempty sum is determined by the first and last retained edges on its path, which may coincide.
There are $b$ possible single edges and at most $bL$ possible pairs, since the lower edge has at most $L$ ancestors within range.
Each pair of distinct edges survives with probability at most $\theta^2$.
Including the empty sum, the expected number of distinct sums is at most $1+\theta b+\theta^2 bL$.
Restoring the skipped forest edges adds to each sum one of at most four vectors, namely the projected sums of subsets of the at most two skipped edges.
Hence
\[
 \E N_X\le4(1+\theta b+\theta^2 bL)\le(8+4\theta^2 L)b,
\]
as required.
\end{proof}

\section{Coordinates in a maximum determinant basis}\label{sec:basis}

As in Propositions~\ref{prop:weighted} and~\ref{prop:girth}, let $Y$ be a finite set of nonzero integer vectors distinct up to sign, with $s=\rank Y>0$, and let $h_v\ge1$ be weights satisfying \eqref{eq:variation} in the saturated lattice of $\spn Y$. Work in lattice coordinates in which $Y\subseteq\Z^s$ and let
\[
 B=(b_1,\ldots,b_s),\qquad
 \delta=|\det B|,\qquad L=2\Delta/\delta,\qquad c(v)=B^{-1}v ,
\]
where $B$ maximizes the absolute determinant among bases of $Y$.
Write $h_i=h_{b_i}$.
By completing any square minor with the complementary identity columns, every minor of the matrix of the $c(v)$ has absolute value at most one.
Applying \eqref{eq:variation} to $B$ and one more column $v$ gives
\begin{equation}\label{eq:norm}
 h_v+\sum_{i=1}^s h_i|c_i(v)|\le L .
\end{equation}
This includes $v=b_i$, so $2h_i\le L$ and $\delta\le\Delta$.

Let $U$ be the set of rows in which some $c(v)$ has a nonintegral entry, and $V$ its complement.
We call these the fractional and integral rows, respectively.
For $x\in\R^s$ write $[x]=x+\Z^s$ for its residue.
Define
\[
 \Gamma=\{[\pm c(v)]:v\in Y\},\qquad
 g=|\Gamma|,\qquad G=\langle\Gamma\rangle\subseteq B^{-1}\Z^s/\Z^s .
\]
The group on the right has order $\delta$, so $g\le |G|\le\delta$.
We include both signs because later we orient columns according to projections.
Zero belongs to $\Gamma$ by the basis columns.
This use of residues is related to the shifted Heller constant of Averkov and Schymura \cite{AS}.

\begin{lemma}\label{lem:residues}
The fractional rows satisfy
\begin{equation}\label{eq:torus}
 g\sum_{i\in U}h_i\le54\Delta .
\end{equation}
\end{lemma}
\begin{proof}
For $x\in G$ set $\rho(x)=\sum_i h_i\,\operatorname{dist}(x_i,\Z)$, taking any representative.
This function is subadditive and $\rho(\gamma)\le L$ for each $\gamma\in\Gamma$ by \eqref{eq:norm}.
In the graph on $G$ with steps in $\Gamma$, the translates of $\Gamma$ centered at every third vertex of a shortest path are disjoint.
Otherwise two vertices at distance at least three would be joined by a path of length at most two.
Thus a shortest path has length at most $3|G|/g$, so $\rho(x)\le6\Delta/g$ for all $x$.

For a uniform element of $G$ the projection onto a row in $U$ is uniform on a subgroup of $\R/\Z$ of some order $q\ge2$. Its mean distance to an integer is
\[
 \frac{1}{q^2}\sum_{j=0}^{q-1}\min(j,q-j)=\frac{\lfloor q^2/4\rfloor}{q^2}\ge\frac29 .
\]
Taking expectations proves \eqref{eq:torus}.
\end{proof}

\subsection{The integral rows}
The matrix $Q$ of coordinates on $V$ is totally unimodular.
Its nonzero directions therefore form a simple regular matroid.
Each such direction has a unique representative up to sign among its nonzero columns, since the entries are $0,\pm1$.
Assign to each direction the largest weight of any of its lifts to $Y$.

\begin{lemma}\label{lem:integral}
The sum of the weights on any circuit of these directions is at most $L$.
Their total weight is at most $|V|L$.
Furthermore, one can choose a maximum determinant basis of $Y$ so that the integral rows have the sampling property in Lemma~\ref{lem:regular}(ii), with their index set $V$ unchanged.
\end{lemma}
\begin{proof}
Choose one heaviest lift per direction.
Extend all but one member of a circuit on $V$ to a basis on those rows.
Use the lifted columns together with the omitted circuit member and the original basis columns $b_i$ for $i\in U$.
This is a tuple of $s+1$ columns.
Omitting any circuit member gives a basis on $V$, with determinant $\pm1$ there by total unimodularity.
Expansion along the $U$ basis columns gives absolute determinant $\delta$ in the original lattice.
Thus \eqref{eq:variation} bounds the circuit weight by $2\Delta/\delta=L$.
The total follows by Lemma~\ref{lem:regular}(i) and \eqref{eq:norm}.

All weights are at least one, so all circuits have size at most $L$.
Lift the basis given by Lemma~\ref{lem:regular}(ii), leaving the old $U$ basis columns in place.
The new basis still has absolute determinant $\delta$.
Its coordinate change, in row order $U,V$, has the form
\[
 c'_V=R^{-1}c_V,\qquad c'_U=c_U-TR^{-1}c_V ,
\]
where $R$ is the unimodular basis matrix on $V$ and $T$ contains the upper parts of the chosen lifts.
The $V$ rows remain integral.
If a row of $U$ became integral throughout, testing it on the old $V$ basis columns would make the corresponding row of $TR^{-1}$ integral.
The old row would then have been integral throughout as well.
This proves the assertion.
After changing the basis we always form the residues anew.
\end{proof}

\subsection{Widths of lifts}
Fix any subset $I\subseteq V$ of size $a$.
Orient each column with nonzero projection onto $I$ so that the first nonzero retained entry is positive.
Write $z$ for this oriented projection.
Distinct $z$ represent distinct directions.
In expressions involving oriented columns we change the signs of all coordinates together.
For each $i\in U$ set
\[
 w_{zi}=\max_{c_I(v)=z}c_i(v)-\min_{c_I(v)=z}c_i(v).
\]
These widths use all lifts, even if later we count only some of them. In particular the lifts for different directions may be chosen independently.

\begin{lemma}\label{lem:width}
For each $i\in U$ we have $w_{zi}\le1$ and $\sum_z w_{zi}\le2a$.
\end{lemma}
\begin{proof}
A minor using row $i$, a row where $z$ is nonzero, and two lifts of $z$ gives $w_{zi}\le1$.
For a circuit of $\ell$ directions choose $\ell-1$ rows of $I$ witnessing rank $\ell-1$.
On those rows every $\ell-1$ members are independent, since projection is injective on the circuit span.
All corresponding determinants are $\pm1$.
Adjoin row $i$ and choose one lift per direction.
Varying the lifts independently as in Lemma~\ref{lem:variation}(i), the determinant varies over a range of length $\sum_z w_{zi}$ on that circuit.
It lies in $[-1,1]$, so this sum is at most two.
Apply Lemma~\ref{lem:regular}(i) with weight $w_{zi}$ and bound two to the simple regular matroid on the projected directions.
\end{proof}

\section{Counting lifts in residue classes}\label{sec:counts}
We first bound the number of different columns in a single residue class.
We then exploit the integral rows to count across classes.
This distinction matters because multiplying the number of integral directions by $g$ would give too large an error in Proposition~\ref{prop:girth}.

\subsection{The shifted column bound}
A family of binary words \emph{shatters} a set of coordinates if it realizes every binary word there.
Its VC dimension is the largest size of a shattered set.
We will use the following strengthening of the Sauer--Shelah bound \cite{Sauer,Shelah}, often called Pajor's lemma \cite{Pajor}.

\begin{lemma}\label{lem:pajor}
The number of words in a binary family is at most the number of coordinate sets it shatters.
\end{lemma}
\begin{proof}
Induct on the number of coordinates, the zero-coordinate case being immediate.
Split the words by the last bit and delete that bit to get two families.
Their sizes sum to the size of their union plus the size of their intersection.
Each set shattered by the union is shattered in the original family.
Each set shattered by the intersection is also shattered with the last coordinate adjoined.
These two lists are disjoint, so induction gives the claim.
\end{proof}

For clarity we state the three facts used from Pribytkova et al.\ \cite[Lemmas~2, 4 and 5]{PGTM}. The first is due to Averkov and Schymura \cite{AS}. Let $X$ have distinct columns in $\{-1,0,1\}^b$ and let $0\ne t\in[0,1/2]^b$. Suppose that after adding $t$ to each column every square minor has absolute value at most one. Let $\mathcal F$ be the family of supports of the original columns of $X$.
\begin{enumerate}
\item Each support occurs at most twice.
\item If every $t_i<1/3$, then $\mathcal F$ has VC dimension at most two.
\item For $t_i>0$ and $a\in\{-1,0\}$, the number of columns with $i$th entry $a$ is at most $s(\lfloor1/|t_i+a|\rfloor,b)-b+1$, where $s(d,b)$ is the maximum number of nonzero pairwise nonparallel columns in a rank-$b$ $d$-modular integer matrix with $b$ rows.
\end{enumerate}

\begin{lemma}\label{lem:shift}
Let $A$ be a real matrix with $b$ rows and all square minors bounded in absolute value by one.
In any one residue class modulo $\Z^b$ its columns take at most $4(1+b^2)$ distinct values.
\end{lemma}
\begin{proof}
For $b=0$ there is at most one distinct column. Otherwise retain just the distinct columns in the given class. Negating rows if needed, write these columns as $x+t$ with $x\in\Z^b$ and a common $t\in[0,1/2]^b$. The entry bound gives $x\in\{-1,0,1\}^b$. If $t=0$, Heller's theorem \cite{Heller} gives at most $2\binom{b+1}{2}+1$ columns including signs and zero, by restricting to independent rows.

For $t\ne0$ apply the three facts above to the columns $x$. If all $t_i<1/3$, (i), (ii) and Lemma~\ref{lem:pajor} give at most $2(1+b+\binom b2)$ columns. Otherwise choose $t_i\ge1/3$. The two possible entries $x_i=-1,0$ both satisfy $|x_i+t_i|\ge1/3$. By Kroeker and Lund \cite[Corollary~5.2, with $p=5$]{KL},
\[
 s(3,b)\le b+4\binom b2 .
\]
Thus (iii) gives at most $2(s(3,b)-b+1)\le4b^2$ columns in total. All three bounds suffice.
\end{proof}

\subsection{Nonzero projections}
Return to the coordinates of Section~\ref{sec:basis}.
Retain $I\subseteq V$ and $J\subseteq U$, of sizes $a$ and $b$, respectively.
As before orient each nonzero projection $z$ on $I$ consistently.
Group the oriented columns by the pair
\[
 (z,\gamma),\qquad \gamma=[c(v)]\in\Gamma .
\]
The residue here is taken on \emph{all} rows, including rows outside $I\cup J$.
Within a group we count distinct restrictions to $J$, calling each such restriction a pattern.
Let $N$ be the number of nonzero directions on $I$.

\begin{lemma}\label{lem:patterns}
The following bounds hold for the groups with nonzero projection.
\begin{enumerate}
\item For each fixed $\gamma$, the total number of patterns beyond the first in each nonempty group is at most $2ab+\binom b2$.
The same bound holds after deleting arbitrary columns.
\item The number of nonempty groups, summed over $\gamma$, is at most $N+4\delta a$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Inside one group each row of $J$ takes at most two values, since differences are integral and the width is at most one by Lemma~\ref{lem:width}.
Encode the smaller value by zero and the larger by one.
A triple cannot be shattered.
Otherwise choose the patterns $000,110,101,011$ on the triple.
Append a row on which $z$ is nonzero and subtract the first column from each of the others.
The resulting determinant has magnitude two.

Fix $\gamma$.
A given row varies in at most $2a$ groups, since its width is one at every such $z$ and the widths sum to at most $2a$.
A pair of rows can be shattered in at most one group.
Indeed, for two distinct directions $z,z'$ choose patterns $11,00$ in the first group and $10,01$ in the second.
Append two rows of $I$ on which $z,z'$ have determinant $\pm1$, available by independence and total unimodularity.
Subtract within each pair of columns.
On the first two rows the differences are $(1,1)$ and $(1,-1)$, and on the appended rows both differences vanish.
Thus the four-row minor has magnitude two, a contradiction.
Sum Lemma~\ref{lem:pajor} over the groups, counting the empty set once per group and the singletons and pairs as above.
None of the bounds increases upon deleting columns.

(ii) Reveal the coordinates in $U$ one at a time, including those outside $J$.
Before any are revealed there are $N$ groups.
Suppose revealing row $i$ increases the size of the image of the subgroup $G$ on the revealed coordinates from $d$ to $dq$.
If $q=1$, no group splits.
Otherwise every fixed previous residue has possible next coordinates in a coset of the order-$q$ subgroup of $\R/\Z$, since the kernel of forgetting this coordinate has size $q$.
Thus their real representatives are spaced by at least $1/q$ when distinct modulo one.

For a fixed $z$ there are at most $d$ previous residues.
For each, the next coordinate is in a real interval of length $w_{zi}$ and gives at most $1+q w_{zi}$ distinct residues.
The increase for this $z$ is at most $dq w_{zi}$.
Summing over $z$ gives at most $2adq$ by Lemma~\ref{lem:width}.
The successive strictly larger image sizes $dq$ at least double, so their sum is at most $2|G|\le2\delta$.
This proves (ii).
\end{proof}

For later use, keep the original signs of the columns and define
\[
 M(I,J)=\#\{([c(v)],c_{I\cup J}(v)):v\in Y\}.
\]
For zero projections on $I$, Lemma~\ref{lem:shift} gives at most $4(1+b^2)$ patterns per residue with the original signs.
For nonzero projections, Lemma~\ref{lem:patterns} counts oriented pairs.
One extra sign recovers both the original residue and the original pattern.
Consequently
\begin{align}
 M(I,J)&\le 4g(1+b^2)+2\left[N+4\delta a+g\left(2ab+\binom b2\right)\right]\notag\\
 &\le 2\left[N+4\delta a+4g(1+b^2+ab)\right].\label{eq:patterns}
\end{align}

\section{The weighted estimate}\label{sec:weighted}
We first bound the total weight of columns with a nonzero projection onto all integral rows.
A tie-breaking rule in choosing a basis lets us use the same counting argument at every weight threshold.

\begin{lemma}\label{lem:nonzero}
Among the maximum determinant bases, choose $B$ whose list of weights, sorted in increasing order, is lexicographically greatest. In the resulting coordinates,
\[
 \sum_{v:\ c_V(v)\ne0}h_v\le 164\Delta s .
\]
\end{lemma}
\begin{proof}
Group the oriented columns as in Section~\ref{sec:counts}, taking $I=V$ and $J=U$.
The heaviest column from each group contributes in total at most $g|V|L\le 2\Delta s$ by Lemma~\ref{lem:integral}, since each direction occurs in at most $g$ groups.

Suppose two members of the same group differ on row $i\in U$.
Their weights cannot both exceed $h_i$.
In fact their entries there differ by one in absolute value.
Choose $j\in V$ where their common oriented projection is nonzero.
Their determinant on rows $i,j$ has magnitude one, so they can replace basis columns $b_i,b_j$ without changing the absolute determinant.
If both new weights exceeded $h_i$, the least weight of the replaced pair would strictly increase, improving the sorted list.
This is true even if $h_j$ is very large.

For $t>0$ retain only columns of weight at least $t$ and put $U_t=\{i\in U:h_i\ge t\}$.
Within each surviving group all rows outside $U_t$ are constant.
The remaining patterns on $U_t$ distinguish the columns, because $Y$ has no sign duplicates.
By Lemma~\ref{lem:patterns}(i) the number beyond one per surviving group is at most
\[
 g\left(2|V||U_t|+\binom{|U_t|}{2}\right)\le3gs|U_t| .
\]
Integrate over $t>0$. In a group of weights $w_1,\ldots,w_m$ the integral of the number beyond one is $\sum_j w_j-\max_j w_j$. Thus the remaining weight is at most
\[
 3gs\sum_{i\in U}h_i\le 3\cdot54\Delta s
\]
by Lemma~\ref{lem:residues}. Adding the heaviest columns proves the bound.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:weighted}]
Keep the hypothesis of the proposition fixed.
We induct on $s<r$, with the empty case immediate.
Choose a maximum determinant basis of $Y$ and write $\delta$ for its absolute determinant.
By \eqref{eq:norm} every weight is at most $2\Delta/\delta$.
Put
\[
 T=\min\left\{\frac{200\Delta}{s},\,\frac{\Delta}{32\delta}\right\}.
\]
The outer induction hypothesis \eqref{eq:main} applies to $Y$ itself at rank $s$ and integer determinant bound $\delta$. Therefore
\begin{equation}\label{eq:light}
 \sum_{h_v\le T}h_v\le T\left(\binom{s+1}{2}+C(\delta-1)s\right)
 \le (200+C/32)\Delta s .
\end{equation}

Restrict to the columns of weight greater than $T$, working in their saturated lattice.
If the restriction is empty, \eqref{eq:light} suffices. Otherwise it still satisfies \eqref{eq:variation} by Lemma~\ref{lem:variation}(ii).
Choose a new maximum determinant basis with the tie-breaking rule of Lemma~\ref{lem:nonzero}, and denote its sets of rows and number of residues by $U',V',g'$.
By that lemma the weight with nonzero projection on $V'$ is at most $164\Delta s$.
It remains to count the columns projecting to zero on $V'$.

If $u=|U'|\le s/2$, these columns have rank at most $s/2$.
Lemma~\ref{lem:variation}(ii) and the second induction give total weight at most $(C/16)\Delta s$ for them.
If $u>s/2$, every new basis weight exceeds $T$, and Lemma~\ref{lem:residues} gives $g'uT\le54\Delta$.
This rules out $T=200\Delta/s$, so
\[
 g'u\le 54\cdot32\delta .
\]
By Lemma~\ref{lem:shift} on the $u$ rows there are at most $4g'(1+u^2)\le8g'u^2$ such columns.
Each still has weight at most $2\Delta/\delta$ by the \emph{original} basis.
Hence their total weight is at most
\[
 16g'u^2\Delta/\delta\le16\cdot54\cdot32\Delta s<3\cdot10^4\Delta s .
\]
In both cases the sum of all contributions is at most
\[
 \bigl(200+C/32+164+C/16+3\cdot10^4\bigr)\Delta s\le(C/8)\Delta s .
\]
This proves the inner induction. The only use of the column theorem was at the strictly smaller rank $s$ in \eqref{eq:light}.
\end{proof}

\section{Long circuits and random projections}\label{sec:girth}

The last step uses a sampling version of the packing lemma of Haussler \cite{Haussler}.
We pass from the fixed sample size in the Haussler--Chazelle argument to independent sampling.

\begin{lemma}\label{lem:packing}
Let $\mathcal F$ be a family of $m$ binary words of VC dimension at most $d$, with $d\ge1$.
Suppose distinct words differ in at least $h>0$ positions.
Retain each position independently with probability $q=\min(1,4d/h)$.
The expected number of different restricted words is at least $m/2$.
\end{lemma}
\begin{proof}
We may assume $q<1$ and $m\ge2$. Let $n$ be the word length and $M_j$ the number of distinct restrictions to a uniformly random set of $j$ positions. The two inequalities in the proof of Mustafa \cite[Lemma~1.1]{Mustafa}, applied with sample size $j+1$, give
\[
 2dm\ge (j+1)\frac hn(m-\E M_j)\qquad(0\le j<n).
\]
Here the sample size is left variable in the two estimates for the expected edge weight, before Mustafa substitutes $4dn/h$ for it. The inequality also holds for $j=n$ since $M_n=m$.

The number $S$ of retained positions has distribution $\operatorname{Bin}(n,q)$. Conditional on $S=j$, the sample is uniform. Integrating the probability generating function gives
\[
 \E\frac1{S+1}=\int_0^1(1-q+qx)^n\,dx
 =\frac{1-(1-q)^{n+1}}{(n+1)q}\le\frac1{nq}.
\]
Thus $\E M_S\ge m(1-2d/(hq))=m/2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:girth}]
Assume $s>0$.
Choose a maximum determinant basis adapted to sampling on $V$ as in Lemma~\ref{lem:integral}.
Set its $s$ columns aside.
Fix the original signs of the remaining columns and partition them by their full residues $[c(v)]$.

\step{Separation within a residue class}
If two distinct remaining columns agree outside $j$ rows, their difference is a linear combination of the $j$ corresponding basis columns.
This gives a dependent set of size at most $j+2$.
Consequently $j\ge k-2$.
In the same residue class the difference of their coordinate vectors is integral.
Its $\ell_1$ norm is at least $k-2$ and at most $2L$ by \eqref{eq:norm}.
If $k-2>2L$, there is at most one remaining column per class, and $|Y|\le s+\delta\le s+\Delta$.
Otherwise we have
\begin{equation}\label{eq:delta}
 \delta\le\frac{4\Delta}{k-2}\le\frac{12\Delta}{k}.
\end{equation}

\step{Sampling retains a positive fraction}
In any one class there are at most three values per coordinate, since these values are congruent modulo one and belong to $[-1,1]$.
Encode the values of each row injectively by two bits.
A set of $j$ bits involves at most $j$ rows, so by Lemma~\ref{lem:shift} it sees at most $4(1+j^2)$ words.
As $2^9>4(1+9^2)$, the VC dimension is at most eight.
The bit distance between distinct words is at least $k-2$.

Sample the same two bit positions per row across all classes, retaining each bit independently with probability $q=\min(1,32/(k-2))$.
Keep a row if either bit is retained.
Rows are retained independently with probability
\[
 \theta=1-(1-q)^2\le 68/k .
\]
For $k\le34$ this follows from $\theta\le1$. For $k>34$ use $\theta\le2q=64/(k-2)\le68/k$.
Retaining the full row distinguishes every pair that was distinguished by the sampled bits within its class.
Let $I,J$ be the retained integral and fractional rows.
Lemma~\ref{lem:packing}, summed over the original classes, gives
\begin{equation}\label{eq:survive}
 |Y|-s\le 2\E M(I,J).
\end{equation}
Here $M(I,J)$ includes the full original residue, so equal projections in different classes are counted separately.

\step{Counting the surviving columns}
Put $a=|I|$ and $b=|J|$. The adapted basis and Lemma~\ref{lem:regular}(ii) give $\E N\le24s+12\theta^2 Ls$. In addition,
\[
 \E a\le\theta s,\qquad
 \E(b^2+ab)=|U|\bigl(\theta+(s-1)\theta^2\bigr).
\]
The latter identity follows by counting ordered pairs of retained rows with first row in $U$, allowing equality.
By \eqref{eq:torus}, $g|U|\le54\Delta$.
Combining \eqref{eq:patterns}, \eqref{eq:delta} and \eqref{eq:survive}, using $g\le\delta\le\Delta$ and $L\le2\Delta$, we obtain
\begin{align*}
 |Y|
 &\le s+4\,\E\left[N+4\delta a+4g(1+b^2+ab)\right]\\
 &\le s+4\left[24s+24\theta^2\Delta s+48\Delta\theta s/k
                  +4\Delta(1+54\theta+54\theta^2s)\right]\\
 &\le10^7\left(s+\Delta+\frac{\Delta s}{k^2}\right).
\end{align*}
In the last line use $\theta\le1$ in the term $54\theta$ and $\theta\le68/k$ in the terms containing $s$. The resulting coefficient of $\Delta s/k^2$ is $4(240\cdot68^2+48\cdot68)<10^7$.
This proves Proposition~\ref{prop:girth} and completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\phantomsection\addcontentsline{toc}{section}{Use of artificial intelligence}
\section*{Use of artificial intelligence}
The proofs of the new results in this paper were obtained by ChatGPT Astra 6.3, which also wrote most of the manuscript. The author has reviewed portions of the argument but has not yet independently verified every detail.

\clearpage
\phantomsection
\end{document}